\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,txfonts,microtype,indentfirst}
\usepackage[paper=a4paper,textwidth=15cm,textheight=24cm,centering]{geometry}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,
urlcolor=blue,linktoc=all]{hyperref}
\hypersetup{pdftitle={Lattice points in tubes and plane restrictions on the three-torus
under Vojta's inequality}}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\disc}{\operatorname{Disc}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\bfx}{\mathbf f}
\newcommand{\red}{\mathrm{red}}
\newcommand{\dlog}{\mathrm d\log}
\newcommand{\Tube}{\mathcal T}
\newcommand{\Sphere}{\mathcal S}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\GG}{\mathbb G_m}
\newcommand{\Voj}{\textup{(V)}}

\title{Lattice points in tubes and plane restrictions on the three-torus under Vojta's inequality}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
\begin{minipage}{14cm}\centering
{\Large\bfseries\@title\par}
\end{minipage}\par
\medskip
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}}
\makeatother
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\hypersetup{pdfauthor={Ziming Wang}}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 11P21.
Secondary 11G50, 42B10, 35P99. \textit{Key words and phrases.} Lattice points, toral
eigenfunctions, Fourier restriction, integral points, truncated height inequalities.}
\endgroup
\begin{abstract}
Assume the bounded-degree truncated Vojta inequality stated in \cite[Theorem~A]{OAI}.
We prove that a tube of fixed radius about any affine line in $\R^3$ contains
a bounded number of lattice points on a sphere centered at the origin, uniformly
in the sphere and the line. This gives the lossless $L^2$ estimate proposed by
Huang and Zhang \cite{HZ} for plane patches on the three-torus with bounded lift
diameter. For tube radii $1\le U\le R$ on a sphere of radius $R$ we obtain
$O_\eta(U^\eta(1+U^{3/2}R^{-1/2}))$ points for every $\eta>0$. A family of
examples shows that $R^{1/3}$ is the sharp threshold for the bound $O_\eta(U^\eta)$.
\end{abstract}

\begingroup
\small
\setlength{\baselineskip}{10.3pt}
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
On the flat torus $\T^d=\R^d/\Z^d$ with normalized volume, a solution of
$-\Delta u=4\pi^2R^2u$ has the form
$$
u(x)=\sum_{\xi\in\Z^d,\ |\xi|=R} a_\xi e^{2\pi i\xi\cdot x}.
$$
Bourgain and Rudnick \cite[Conjecture~1.9, (1.26)]{BR} asked whether the $L^2$ norm of
$u$ on a fixed real analytic hypersurface is bounded by a constant times
$\|u\|_{L^2(\T^d)}$, independently of $R$. For a plane patch on $\T^3$,
Huang and Zhang \cite{HZ} proposed this bound explicitly in (1.20) of their
2019 preprint. They obtained a loss of $R^{1/12+\epsilon}$ for general planes
and proved the uniform-in-frequency bound for each fixed rational normal.

For a plane with unit normal $v$, the restricted frequencies are the orthogonal
projections onto $v^\perp$. Frequencies in a unit disk after projection lie
in a unit tube before projection. Equivalently, one can count points in two
transverse unit bands as in \cite{HZ}. In fact, two bands with normal vectors
making an angle bounded away from $0$ and $\pi$ lie jointly in a tube of
bounded radius, by inversion of the two normal coordinates on their span.
Conversely, a unit tube lies in the intersection of two orthogonal bands
of bounded width. Zhang and Zhu \cite[Conjecture~2.4 and Theorem~2.5]{ZZ}
relate the best restriction bound for patches of unit diameter to the square
root of this count, up to constants. Gao, Zhang and Zhang
\cite[Theorems~1.1 and 1.2, Section~8]{GZZ} prove the upper bound for smooth
compact hypersurface patches of nonvanishing Gauss--Kronecker curvature.
For hyperplanes their determinant estimate gives a loss of
$(\log R/\log\log R)^{(d-1)/2}$ at high frequency, uniformly in the normal.

We treat the flat case in dimension three using the truncated height inequality
of \cite[Theorem~A]{OAI}, in the form \Voj\ specified in Section~\ref{sec:v}.
We take this inequality as a hypothesis throughout. We do not verify the proof
in that preprint. The lower bounds and the example concerning area below are
unconditional.

\subsection{Main results}
For a positive definite integral quadratic form $Q$ in $d$ variables and an
affine line $\ell\subset\R^d$, write
$$
\Sphere_Q(R)=\{\xi\in\Z^d:Q(\xi)=R^2\},\quad
\Tube_U(\ell)=\{x\in\R^d:\dist(x,\ell)\le U\}.
$$
Here $R=\sqrt N$ for a positive integer $N$. Distances are Euclidean even
when $Q$ is not the Euclidean form.

\begin{theorem}\label{th:tube}\label{th:wide}
Assume \Voj. For each fixed positive definite integral ternary form $Q$,
each $\eta>0$ and all $1\le U\le R$,
\begin{equation}\label{eq:main}
\sup_\ell \#(\Sphere_Q(R)\cap\Tube_U(\ell))
\ll_{Q,\eta} U^\eta(1+U^{3/2}R^{-1/2}).
\end{equation}
In particular, for each $C>0$ the count at radius $C$ is bounded by a
constant depending only on $Q,C$ for all $N$ and $\ell$.
\end{theorem}

The fixed-radius assertion follows by taking $U=\max(1,C)$ and bounding the
finitely many smaller shells directly. For the Euclidean form and every
$1/3<\alpha<1$, some shells with arbitrarily large $R$ have
$\gg R^{(3\alpha-1)/2}$ points in a tube of radius $R^\alpha$.
Thus the range $U\le R^{1/3}$ in which \eqref{eq:main} costs only $U^\eta$
is sharp among power scales.

\begin{corollary}\label{cor:restriction}
Assume \Voj. Let $\Sigma$ be a plane patch on $\T^3$ parametrized by a
measurable subset of a disk of radius $A$ in a lifted affine plane. For
induced area on this lift,
$$
\|u\|_{L^2(\Sigma)}\ll_A\|u\|_{L^2(\T^3)}
$$
uniformly in the direction and position of the disk. If $A=U^{-1}$ with
$1\le U\le R$, then for every $\eta>0$,
\begin{equation}\label{eq:small}
\|u\|_{L^2(\Sigma)}
\ll_\eta U^{-1+\eta}(1+U^{3/2}R^{-1/2})^{1/2}\|u\|_{L^2(\T^3)}.
\end{equation}
\end{corollary}

A fixed finite collection of lifts is allowed by summation. Prescribing the area alone gives
no uniform estimate, as shown in Remark~\ref{rem:area}. In higher dimensions
we obtain the fixed-patch bound when the coordinates of the normal span a
space of dimension at most three over $\Q$. The constant may depend on
the rational subspace containing the normal.

Our proof of \eqref{eq:main} places the points on curves that vary with both
the shell and the line. We use the following uniform estimate in every
ambient dimension.

\begin{theorem}\label{th:curve}
Assume \Voj. Fix $d\ge2$, $D\ge1$ and $Q$. Let $Y\subset\PP^d$ be a
geometrically integral projective curve over $\overline{\Q}$ of degree at most
$D$ in the projective closure of $Q(x)=N$. For every $U\ge1$ and $\eta>0$,
$$
\#\{x\in\Z^d:[x:1]\in Y,\ x\in\Tube_U(\ell)\}\ll_{d,Q,D,\eta} U^\eta.
$$
The bound is independent of $N$, $Y$ and $\ell$.
\end{theorem}

To see the two roles of \Voj, first normalize the shell to a fixed quadric.
A tuple of normalized points shares a denominator. The truncated count in
\Voj\ charges a prime of this denominator only once, independently of the number
of factors. Two blowups measure the diameter of a cluster and the departure
of its difference vectors from rank one. For $U<R^{1/3-\gamma}$, their
contributions force every sufficiently long tuple into a fixed proper closed
subset of a power of the quadric. A tensor product argument then supplies
one extra equation for the cluster.

On a curve the denominator problem changes. The affine coordinate functions
have a bounded number of poles, but the curve and the functions can both vary.
Their leading polar vectors are isotropic for $Q$, so a bound on their
projections perpendicular to the tube controls the full vectors. This
observation relates the primes of contact with the poles to the heights of
a few marked points. We can then apply \Voj\ to a power of a fixed variety
once more. A rational curve with two poles requires a separate argument
using Laurent interpolation and perfect matchings.

There is a related concentration argument for spherical caps in Wang
\cite[Theorem~1.2 and Proposition~3.2]{Wang}, using the diagonal on an
equal-norm complete intersection. A tube of radius $1\le U\le R$ meets the sphere in at most two
sets of diameter $O(\sqrt{RU})$. At that radius the cap estimate for
center zero gives $O_\epsilon((RU)^{\epsilon/2}(1+U))$, which still
depends on $R$ at fixed $U$. On curves without real points at infinity,
Barreto and Price \cite[Corollary~1.4 and Lemma~2.3]{BP} give a uniform
$O_\epsilon(P^\epsilon)$ count in a box of radius $P$ over $\Q$.
Indeed, the normalization has at least two geometric points above infinity
and hence nonnegative log canonical degree. See also
\cite[Proposition~4.1]{Wang} in dimension three. In Theorem~\ref{th:curve}
the transverse width alone controls the count, even when the axial extent
is arbitrarily large.

Radomskii \cite[Theorem~1.1]{Rad} counts points of a binary
quadratic form $q=m$ in sets of $q$-diameter at most $m^{1/2-\epsilon}$.
That estimate applies to short arcs of planar ellipses. Our curves can be
nonplanar. L.~Zhang and W.~Zhang \cite{ZhZh} use the empty-boundary height
inequality on fiber powers to study zero sums on lattice circles. For elliptic
curves, Abramovich \cite{Abr} uses fiber powers to count stably integral
points. Goel \cite[Theorems~1.1 and 1.2]{Goel} uses the truncated inequality
for minimal elliptic integral points and unit equations. Integrality here
is given in the original coordinates on the quadric. In the parameters on
the normalization we must bound the primes of possible nonintegrality
simultaneously for the entire set of points.

\subsection{Organization}
Section~\ref{sec:v} gives the arithmetic input and two selection arguments.
Section~\ref{sec:diag} produces the extra equation. Section~\ref{sec:mark}
reduces Theorem~\ref{th:curve} to genera zero and one, treated in
Sections~\ref{sec:rat} and \ref{sec:ell}. Section~\ref{sec:width} proves
Theorem~\ref{th:tube} and Corollary~\ref{cor:restriction} and gives the examples.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item We write $A\ll B$ if $A\le cB$ for a constant uniform in the varying
parameters, and $A\sim B$ if also $B\ll A$. In the curve argument $d,D,Q$
are fixed.
\item We write $L=\log(2U)$, $\log^+a=\max(0,\log a)$ for $a>0$ and
$\log^+0=0$. In estimates $c(B+L)+O_m(1)$ the coefficient $c$ is independent
of the number $m$ of factors. The additive constant may depend on $m$.
\item Vector norms are Euclidean or Hermitian at infinity and maximum norms
at finite places. A quadratic form on complex vectors is evaluated without
conjugation.
\end{itemize}

\section{Heights and the choice of tuples}\label{sec:v}
\subsection{The truncated inequality}
We use absolute logarithmic Weil heights, with the additivity, functoriality
and local descriptions in \cite{HS,Voj}. Let $F$ be a number field. At a place
$v$ over $p$ use the absolute value extending the ordinary one on $\Q_p$ and set
$$
n_v=\frac{[F_v:\Q_p]}{[F:\Q]},\quad
d(F)=\frac{\log|\disc F|}{[F:\Q]},\quad
w_v=\frac{\log\#\kappa(v)}{[F:\Q]}\quad(v\text{ finite}),
$$
where $\kappa(v)$ is the residue field and $\Q_\infty=\R$.
For $a\in F^\times$ and $v$ finite,
$n_v\log|a|_v=-w_v\ord_v(a)$ with $\ord_v(F^\times)=\Z$.

\medskip
\noindent\textbf{Hypothesis \Voj.}
Let $W$ be a smooth projective geometrically integral variety over a number
field $K$, let $D$ be a reduced divisor with geometric simple normal crossings,
possibly empty, and let $M$ be a big line bundle. Fix a proper model with
boundary over the ring of integers outside finitely many places. Given an
integer $b\ge1$ and a rational $\epsilon>0$, there is a proper closed
$Z\subset W$ containing $D$ such that for $P\in(W\setminus Z)(\overline K)$,
$F=K(P)$, $[F:K]\le b$,
\begin{equation}\label{eq:V}
h_{K_W+D}(P)\le d(F)+N_F^{(1)}(D,P)+\epsilon h_M(P)+O(1).
\end{equation}
Here $N_F^{(1)}$ is the sum of $w_v$ over the finite places in the model where
$P$ reduces into the boundary. A place counts once even at a crossing.
The exceptional set and the constant depend only on the fixed data, $b$ and
$\epsilon$. This is the existence part of \cite[Theorem~A]{OAI} restricted to
the pairs used here. We require it for each fixed degree bound $b$.

We often work in a common field $F'\supset F$. The sum of the first two terms
on the right of \eqref{eq:V} can only increase under this replacement.
Indeed, above a place $v$ of contact the loss in the truncated count is
$\sum_{v'\mid v}(e_{v'/v}-1)w_{v'}$, by the local degree formula.
The exponent of the relative different is at least $e_{v'/v}-1$, so the
discriminant formula compensates for this loss \cite[p.~3]{OAI}.
Changing the model at a fixed finite set of primes costs $O(1)$.

For an effective divisor, local heights off its support have lower bounds
that may be taken to be zero outside a fixed finite set of places. Their
sum gives a global lower bound. For the exceptional divisor of a blowup
along an ideal generated by $g_1,\ldots,g_s$ on a chart, the archimedean
local height is $-\log\max_i|g_i|+O(1)$ above a compact subset of the
chart, away from the center. Indeed, on a blowup chart where $g_j$ generates
the pulled-back ideal and all $|g_i/g_j|\le1$, the local equation is $g_j$.
The finitely many such compact pieces suffice.

\subsection{Uniformity and field discriminants}
Taking $D=0$, $M=K_W$ and $\epsilon=1/2$ in \eqref{eq:V} on a smooth
projective variety of general type bounds $h_{K_W}$ on its $K$-points
outside a proper closed set. A positive multiple of $K_W$ is the sum of
an ample and an effective divisor. Off the latter, Northcott's theorem
gives finiteness. This proves weak Bombieri--Lang in positive dimension
over every number field, passing to a smooth projective model on a dense
open set if necessary. Caporaso, Harris and Mazur
\cite[Theorem~1.1]{CHM} therefore give a bound depending only on $g$ for
the number of $\Q$-points on any smooth projective geometrically integral
curve of genus $g\ge2$ over $\Q$.

If $[F:\Q]\le b$ and $F$ is generated by at most $s$ numbers of heights
at most $H\ge1$, then $d(F)\ll_{b,s}H$. Indeed, a linear combination
with bounded integral coefficients separates all embeddings. To find one,
avoid the at most $\binom b2$ hyperplanes of collisions in a grid with
more than $\binom b2$ values in each coordinate. The resulting primitive
element has height $O_{b,s}(H)$. For any algebraic number of degree at most
$b$ and height $h$, the coefficients of its primitive minimal polynomial
are at most $2^b\exp(bh)$ in absolute value, by the product formula for its
Mahler measure. Multiplying the primitive element by the leading coefficient
therefore gives an integral generator of height $O_{b,s}(H)$. The product
of squared differences of its conjugates bounds $|\disc F|$, as required.
The same coefficient estimate yields
\begin{equation}\label{eq:north}
\#\{a\in\overline{\Q}:[\Q(a):\Q]\le b,\ h(a)\le H\}
\ll_b \exp(b(b+1)H)\quad(H\ge0).
\end{equation}

\subsection{Products of finite sets}
Let $S$ be a finite subset of a variety and $V$ a finite-dimensional space
of regular functions on it. If evaluation $V\to\C^S$ is injective, its
$m$-fold tensor power is injective on $V^{\otimes m}$ evaluated on $S^m$.
The same assertion holds with different spaces and sets for the different
factors and with sections of line bundles, after choosing trivializations
at the points.

In particular, on a projective integral curve, evaluation of sections of
a line bundle of degree $a$ at more than $a$ distinct smooth points is
injective. If a multihomogeneous equation on a product of curves is
nonzero there, one can find a tuple where it does not vanish by choosing
more points in each factor than the degree of the restricted bundle.
Disjoint subsets in the separate factors ensure distinct entries.
This applies uniformly to curves of bounded degree in a fixed projective
embedding when the multidegrees of the equations are bounded. On a torus
we first clear the Laurent denominators.

\begin{lemma}\label{lem:selection}
Let $S$ be finite and let $z_1,\ldots,z_s:S\to\overline\Q$, $s\ge1$, have fibers
of size at most $e$ and values of degree at most $b$. Fix $h_0\ge0$ and
an integer $1\le a\le\#S$. Let $B$ be the $a$-th smallest value of
$$
1+h_0+\max_{j\le s}h(z_j(P)),\quad P\in S.
$$
Suppose for every integer $m\ge8$ and each $j$ any subset of size at
least $M_m$ contains $m$ distinct points satisfying
\begin{equation}\label{eq:select}
\sum_{i=1}^m (h_0+h(z_j(P_i)))\le c(B+L)+c_m .
\end{equation}
Here $c$ is independent of $m$ and $c_m,M_m$ are independent of $S,h_0,U$
and the maps. With these constants and $a,b,e,s$ fixed,
$\#S\ll_\eta U^\eta$ for every $\eta>0$.
\end{lemma}

\begin{proof}
All but at most $a-1$ points have $h_0+h(z_j(P))\ge B-1$ for some $j$.
Choose $m>2c+8$. Unless $\#S<a+sM_m$, one index occurs at least $M_m$
times. Applying \eqref{eq:select} gives $m(B-1)\le c(B+L)+c_m$, hence
$B\le c' L$ with fixed $c'$ since $L\ge\log2$.

Fix $\rho>0$, and choose a new $m$ with $m\rho>c(c'+1)$.
For $j=1$, fewer than $M_m$ points can have
$h(z_1(P))>\rho L+|c_m|/m$. Count the others by \eqref{eq:north} and
the fiber bound to obtain $\#S\ll_\rho 1+\exp(b(b+1)\rho L)$.
Choosing $\rho\le\eta/(b(b+1))$ finishes the proof.
\end{proof}

\section{Two blowups on a power of a quadric}\label{sec:diag}
\subsection{A common denominator and the diameter of a cluster}
Let $d\ge3$, $r=d-1$ and
$$
X=\{[x:T]\in\PP^d:Q(x)=T^2\},\quad D_0=X\cap\{T=0\},\quad H=\cO_X(1).
$$
Both $X$ and $D_0$ are smooth. Adjunction gives $K_X+D_0=-(r-1)H$.
Normalize a point of $\Sphere_Q(R)$ to $[\xi:R]$ in $X$. A tuple of $m$
normalized points is defined over $F=\Q(\sqrt N)$. Each has height at
most $\log R+O_Q(1)$ from the integral representative $(\xi,R)$, and
$d(F)\le\log R+O(1)$ by the discriminant $4N$ of the quadratic order
when $N$ is nonsquare.

Let $D_*=\sum_{i=1}^m\pr_i^*D_0$ on $X^m$. For a fixed projective
modification $\pi:W\to X^m$ and $D=(\pi^*D_*)_{\red}$, an $F$-rational
lift $P$ of this tuple satisfies
\begin{equation}\label{eq:common}
N_F^{(1)}(D,P)\le\sum_{p\mid N}\log p+O_m(1)\le 2\log R+O_m(1).
\end{equation}
Outside fixed bad primes the morphism and the containment of the boundary
in the inverse image extend over the models. At every prime away from $N$
the last coordinate is a unit in all factors, and the weights above any
one prime $p$ sum to at most $\log p$. The coefficient of $\log R$ is
independent of $m$.

Assume $1\le U\le R$. For the real geometry alone, reduce $Q$ to the
Euclidean form by a fixed linear transformation. The new tube has radius
at most $c_Q U$. Write a point in the new coordinates as $tv+y$, with
$v$ a unit axial vector and $y\perp v$. If $t,t'$ have the same sign then
$$
|t-t'|^2\le |t^2-t'^2|
=\left||y'|^2-|y|^2\right|\le4c_Q RU.
$$
Split the points by this sign, assigning zero to one part. Return to the
original coordinates and normalize. Any tuple of at least two distinct
points in one part has affine diameter $\delta$ satisfying
\begin{equation}\label{eq:scale}
R^{-1}\le\delta\ll_Q(U/R)^{1/2}.
\end{equation}
It lies within $U/R$ of a line. Every infinite embedding of $F$ preserves
both estimates, since it changes all affine signs together.

\subsection{The rank of the difference vectors}
For $m\ge3$ blow up the small diagonal in $X^m$. The exceptional divisor
$E$ is the projectivization of $T_X^{\oplus(m-1)}$, by subtraction of the
first tangent vector from the others. The rank-one arrays in $E$ form a
smooth relative Segre variety of codimension $(r-1)(m-2)$ in $E$. Blow
up this subvariety and denote the second exceptional divisor by $G$.
Resolve the inverse image of the product boundary, leaving the space over
the affine product unchanged after the two blowups. Hironaka's resolution theorem in characteristic zero allows this over $\Q$. Write $\pi:W\to X^m$
for the composite and use the boundary $D$ of \eqref{eq:common}.

With compatible canonical divisors,
$$
\mathcal E=K_W+D-\pi^*(K_{X^m}+D_*)
$$
is effective. In fact a local generator of the log canonical bundle below
is a wedge of regular and logarithmic differentials. Along a prime divisor
upstairs, with parameter $s$, the polar part of each logarithmic factor
is a multiple of $\mathrm ds/s$. Hence their wedge has at most one simple
pole and only above $D_*$. Over the affine product the ordinary blowup
formula gives
\begin{equation}\label{eq:dis}
\mathcal E=u E_{\rm tot}+wG,\quad
u=r(m-1)-1,\quad w=(r-1)(m-2).
\end{equation}
Here $E_{\rm tot}$ is the total transform of the first exceptional divisor.
The second center has codimension $w+1$ in the first blowup and lies
in $E$ with multiplicity one. Thus $G$ occurs with coefficient $u+w$
after expanding the total transform.

Consider distinct points in a tuple as above with $U/R$ sufficiently
small. The lift is unique and defined over $F$. The real affine quadric
is compact. Projection omitting one coordinate gives a finite choice of
local parameters, with uniformly bounded inverse derivatives on smaller
charts covering it. For small $\delta$ the entire tuple belongs to one
such chart. Form the $r$-by-$(m-1)$ matrix of differences from the first
point in these coordinates. Its largest entry $z$ in modulus satisfies
$|z|\sim\delta$. The matrix differs by $O_Q(U/R)$ per entry from one of
rank at most one, since the projection is linear.

Use $z$ as the generator on the first blowup chart. The divided matrix
has bounded entries and one pivot equal to $1$. Each two-by-two minor
is $O_Q(U/(R\delta))$. Indeed, when $U/(R\delta)\le1$ this follows by
expanding around the nearby rank-one array, and otherwise boundedness
suffices. The second ideal is generated by $z$ and the minors involving
the pivot, since subtracting the product of the pivot column and row
eliminates precisely the remaining entries on the rank-one locus.
At every infinite place this gives
$$
\begin{aligned}
\lambda_{E_{\rm tot}}&\ge\log(1/\delta)-O_m(1),\\
\lambda_G&\ge\min\{\log(1/\delta),\log(R\delta/U)\}-O_m(1)
\ge\log(R\delta/U)-O_m(1),
\end{aligned}
$$
where the last inequality uses $\delta^2\ll_Q U/R$. The relevant sets
upstairs are compact over the smaller real charts, so \eqref{eq:dis}
applies there with bounded local errors. At all other places use
effectivity of $\mathcal E$ itself. Since $u>w$,
$$
\begin{aligned}
h_{\mathcal E}(P)
&\ge (u-w)\log(1/\delta)+w\log(R/U)-O_m(1)\\
&\ge \tfrac12(u+w)\log(R/U)-O_m(1).
\end{aligned}
$$
Subtracting the contribution from $K_{X^m}+D_*$ yields
\begin{equation}\label{eq:diagheight}
h_{K_W+D}(P)\ge
\frac{(2r-1)m-3r+1}{2}\log(R/U)-(r-1)m\log R-O_m(1).
\end{equation}

\subsection{An additional equation}
\begin{proposition}\label{prop:cut}
Assume \Voj. Fix $0<\gamma<1/(2r-1)$. For
$1\le U\le R^{1/(2r-1)-\gamma}$ and $R$ sufficiently large, each part
of $\Sphere_Q(R)\cap\Tube_U(\ell)$ above lies in the zero set of a
polynomial over $\Q$ of degree bounded in terms of $Q,d,\gamma$ that
does not vanish identically on $Q(x)=N$.
\end{proposition}

\begin{proof}
Take $M=\pi^*\sum_i\pr_i^*H$, which is big since the sum is ample and
$\pi$ is birational. With $b=2$ and $\epsilon=1/(2m)$, \eqref{eq:V}
and \eqref{eq:common} give
$h_{K_W+D}(P)\le(7/2)\log R+O_m(1)$ outside a fixed proper closed
subset. The coefficient of $\log R$ in the lower bound
\eqref{eq:diagheight} is at least
$$
\frac{(2r-1)m\gamma}{2}
-\frac{3r-1}{2}\left(1-\frac1{2r-1}+\gamma\right).
$$
Fix $m$ large enough that this exceeds $7/2$. For all sufficiently
large $R$ every tuple of distinct points belongs after lifting to the
exceptional set. Its image is closed and proper by properness and the
dimension bound. Adding pairwise diagonals gives a fixed proper closed
set containing $S^m$ for either normalized part $S$.

Choose a nonzero regular function on the affine product vanishing on
this closed set there. For some fixed $J$ the function belongs to
$V^{\otimes m}$, where $V$ is the space of restrictions of polynomials
of degree at most $J$ to the affine quadric. Evaluation on $S$ cannot
be injective by Section~\ref{sec:v}. A nonzero element in its kernel
gives the required relation after rescaling. On the original shell the
evaluation matrix in a rational basis of the filtered coordinate ring
has rational entries. Its kernel therefore contains a nonzero rational
vector.
\end{proof}

For $d=3$ the additional equation cuts out curves of bounded total
degree on the projective quadric, by B\'ezout. For $d\ge4$ components
can have dimension at least two. This explains the dimension restriction
in Theorem~\ref{th:tube}.

\section{Integral points on curves of bounded degree}\label{sec:mark}
\subsection{Normalization and points at infinity}
We now prove Theorem~\ref{th:curve}, independently of Proposition~\ref{prop:cut}.
A curve contained at infinity contributes no affine points.
A curve not defined over $\Q$ has a distinct Galois conjugate containing
every rational point of the curve. Their intersection has at most $D^2$
points by B\'ezout. We may thus assume that $Y$ is defined over $\Q$.
A general projection to a plane is birational onto a curve of the same
degree and separates the finitely many singular points. Their images
are singular. Indeed, the projection is finite on the curve and a finite
birational map is an isomorphism above the smooth locus of its target.
The plane genus formula bounds both the geometric genus and the number
of singular points in terms of $D$. This also covers a plane curve directly.

Discard the singular points and lift the remaining integral points in
the tube to a finite set $S$ of rational points on the smooth projective
normalization $C_0$. In genus at least two Section~\ref{sec:v} bounds
$\#S$ in terms of $D$. In either smaller genus we may assume $\#S\ge D+2$.
Write $\bfx=(f_1,\ldots,f_d)$ for the original affine coordinate functions
on $C_0$ and
$$
H_\infty=\sum_{A\in T}b_A A
$$
for the pullback of the hyperplane at infinity. It has positive degree at
most $D$. No point of $T$ is real by positive definiteness, so $\#T\ge2$.
The homogeneous coordinate sections have no common zero. Thus at $A$
the maximum of the pole orders of the $f_i$ equals $b_A$. In a local
parameter let $\mathbf c$ be the vector of coefficients of order $-b_A$.
Comparing the coefficients of order $-2b_A$ in $Q(\bfx)=N$ gives
\begin{equation}\label{eq:isot}
\mathbf c\ne0,\quad Q(\mathbf c)=0.
\end{equation}

\subsection{Interpolation and the tube direction}
Let $\nu$ be a real unit vector parallel to the tube and let $P_{\nu^\perp}$
denote orthogonal projection extended complex linearly. For any $c\in\C^d$
with $Q(c)=0$,
\begin{equation}\label{eq:trans}
\|c\|\ll_Q\|P_{\nu^\perp}c\|.
\end{equation}
Indeed, the continuous projection norm on the compact product of the unit
isotropic vectors and the real unit sphere has no zero. A nonzero complex
multiple of $\nu$ cannot be isotropic. If $c=\sum_j\alpha_j\bfx(P_j)$ with
$P_j\in S$ and $\sum_j\alpha_j=0$, we may subtract the same point of
the axis from every sample vector. For isotropic $c$ we obtain
$$
\|c\|\ll_Q U\sum_j|\alpha_j|.
$$
Every field embedding fixes the integral sample vectors and preserves
\eqref{eq:isot}. Thus this estimate applies at every infinite place,
without any arithmetic hypothesis on the axis.

In each case below we choose a field $F$ of bounded degree, a number
$B\ge1$, more than $\deg H_\infty$ marked points from $S$, and a basis of
the space $\mathcal L(H_\infty)$ of rational functions with these allowed
poles. All marked values of the basis functions belong to $F$ and have
height $O(B)$. Evaluation is injective, since a nonzero function in this
space has at most $\deg H_\infty$ zeros. The inverse of a nonsingular
square submatrix has entries of height $O(B)$ by the determinant formula,
since its size is bounded. In particular, the coefficient vectors
$\mathbf a_j$ of $\bfx$ in this basis satisfy
\begin{equation}\label{eq:den}
\sum_{v\ {\rm finite}} n_v\log^+\max_j\|\mathbf a_j\|_v\ll B .
\end{equation}
Here the ultrametric inequality bounds the coefficient norms by the
largest entry norm in the inverse matrix, since the sample is integral.

Suppose in addition that the functional extracting the leading polar term
has entries of height $O(B)$ in $F$. Composing this row with the inverse
matrix expresses $\mathbf c$ as a linear combination of sample vectors
with scalars of height $O(B)$. They sum to zero because the functional
kills constants. Using integrality at finite places and \eqref{eq:trans}
at infinity gives
\begin{equation}\label{eq:lead}
h(c_i)\ll B+L\quad(1\le i\le d).
\end{equation}
For any nonzero component, the sum of $w_v$ over places where it fails
to be a unit is at most $2h(c_i)$, by the product formula. We need no
archimedean estimate for lower polar terms.

\section{Rational curves}\label{sec:rat}
\subsection{At least three poles}
In genus zero a rational sample point identifies $C_0$ with $\PP^1$ over
$\Q$. For each ordered triple $\tau$ of distinct points of $T$, let $t_\tau$
be the coordinate sending these to $0,1,\infty$. Mark $D+2$ points with
smallest values of
$$
H(P)=1+\max_\tau h(t_\tau(P)),
$$
breaking ties arbitrarily, and let $B$ be the largest marked value.
The field $F$ generated by all marked parameter values has bounded degree,
since the splitting field of $T$ has degree at most $D!$. We have $d(F)\ll B$.
All sample parameters belong to $F$, since the rational coordinate chosen
initially and the three corresponding marked values determine each
fractional linear map over $F$. The transitions between the $t_\tau$
have projective coefficient heights $O(B)$, by solving the interpolation
equations at three marks in the two charts. Every pole occurs in some
triple. Taking inverse images of its coordinate $0,1$ or $\infty$ shows
that its coordinates in all charts are in $F$ and have heights $O(B)$.

For each $t=t_\tau$ take the partial fraction basis
$$
1,t,\ldots,t^{b_\infty},\quad
(t-c)^{-j}\quad(c\in t(T)\setminus\{\infty\},\ 1\le j\le b_c),
$$
where multiplicities are indexed by their coordinates. Its marked values
have height $O(B)$ and leading coefficients in $t-c$ and $1/t$ are read
off directly. Exclude the places where any vector coefficient is nonintegral,
two poles meet, or a chosen nonzero leading component at any pole fails to
be a unit. By \eqref{eq:den}, \eqref{eq:lead} and the heights of the finite
poles and their differences, these places have total weight $O(B+L)$.
At any remaining place the highest term in that component would strictly
dominate and have modulus greater than one if an integral sample point
reduced to the pole. This excludes contact with $0,1,\infty$ for the
entire sample.

On $(\PP^1)^m$ take as boundary the sum of these three sections in each
factor. Both the log canonical bundle and our choice of $M$ are
$\cO(1,\ldots,1)$. By \eqref{eq:V} with $\epsilon=1/2$,
\begin{equation}\label{eq:marks}
\tfrac12\sum_{i=1}^m h(t(P_i))\le c(B+L)+O_m(1)
\end{equation}
outside a fixed proper closed subset. The degree bound depends only on $D$.
Section~\ref{sec:v} allows the choice of such a tuple in every sufficiently
large subset. Lemma~\ref{lem:selection} with $h_0=0$, $a=D+2$ and the
maps $t_\tau$ proves the desired count.

\subsection{Two conjugate poles}
If $\#T=2$, the two poles form an imaginary quadratic conjugate pair
of equal multiplicity $k\ge1$. Over their field $F$ choose the coordinate
$t$ sending them to $0,\infty$ and one sample point to $1$. Conjugation
sends this function to $1/t$, as seen on these three points. Hence all
sample parameters have archimedean modulus one. Write
$$
\bfx(t)=\sum_{j=-k}^k\mathbf a_j t^j,\quad l=2k+1.
$$
Mark the $l$ points of smallest $1+h(t)$, including $1$ in case of a tie,
and denote the largest marked value by $B$. Since $l\ge3$, some marked
parameter differs from $\pm1$. It generates $F$, so $d(F)\ll B$.
The Laurent basis gives \eqref{eq:den} and \eqref{eq:lead}. Choose
nonzero components $\alpha$ of $\mathbf a_k$ and $\beta$ of
$\mathbf a_{-k}$.

For each finite place $v$ let $A_v=\max(1,\max_j\|\mathbf a_j\|_v)$.
If $|t|_v>1$, integrality of the coordinate corresponding to $\alpha$
gives $|\alpha|_v |t|_v^k\le A_v|t|_v^{k-1}$. For $|t|_v<1$ use
$\beta$ and $1/t$. The upper bounds are independent of the sample
parameter at each place, so
\begin{equation}\label{eq:joint}
\begin{aligned}
\sum_{v\ {\rm finite}} n_v\max_{P\in S}\left|\log|t(P)|_v\right|
&\le \sum_{v\ {\rm finite}} n_v\log A_v+h(\alpha)+h(\beta)\\
&\le c_2(B+L).
\end{aligned}
\end{equation}
In particular, each height $h(t(P))$ and the total weight of places
where any $t(P)$ is a nonunit are bounded by the last expression.
We next prove $B\ll L$ when $\#S$ is sufficiently large.

\subsection{Local interpolation}
At a place $v$ take any $l$ distinct parameters $t_i$, ordered locally so
$s_i=\log|t_i|_v$ is nondecreasing. Let
$$
L_{ij,v}=\log\frac{\max(|t_i|_v,|t_j|_v)}{|t_i-t_j|_v},\quad
V_v=\sum_{i<j}L_{ij,v}^+,\quad a^+=\max(0,a).
$$
Interpolating the degree $2k$ polynomial $t^k\bfx(t)$ gives
$$
\mathbf a_k=\sum_i\frac{t_i^k\bfx(t_i)}{\prod_{j\ne i}(t_i-t_j)}.
$$
The scalar coefficients sum to zero, since the coefficient of $t^{2k}$
in $t^k$ is zero. Use integrality at the finite places and
\eqref{eq:trans} at infinity. With $e_v=0$ at finite places and
$e_v\ll L$ at infinity this gives
$$
\begin{aligned}
\log|\alpha|_v
&\le \max_i\left\{ k s_i-\sum_{j\ne i}\max(s_i,s_j)\right\}+V_v+e_v\\
&=-\sum_{i=k+2}^{2k+1}s_i+V_v+e_v .
\end{aligned}
$$
The difference of successive expressions in braces is
$(k-i+1)(s_{i+1}-s_i)$, so a maximum occurs at $i=k+1$.
Inversion preserves $L_{ij,v}$ and reverses the ordering of the moduli,
giving $\log|\beta|_v\le\sum_{i=1}^k s_i+V_v+e_v$.
Pairing the largest $k$ values with the smallest $k$ gives
\begin{equation}\label{eq:span}
\log|\alpha\beta|_v\le-(\max_i s_i-\min_i s_i)+2V_v+2e_v.
\end{equation}

\subsection{Averaging over perfect matchings}
Fix $m\ge8l$ and rational $\epsilon>0$. Choose $2m$ distinct parameters
with $t_1=1$ and $1+h(t_i)\ge B$ for $i\ge2$. For each perfect matching
$M$ of these indices take the $m$ ratios $z=t_i/t_j$, $i<j$, on its
edges. As a map $\GG^{2m-1}\to\GG^m$ this is dominant, since the pairs
are disjoint and even the pair containing $1$ has a free entry.
Apply \eqref{eq:V} to the three-marked product used in \eqref{eq:marks}
with tolerance $\epsilon$ and degree bound two. The union of the preimages
of its exceptional set over all matchings is a fixed proper closed subset
of $\GG^{2m-1}$. When $\#S$ exceeds a bound depending on $m,\epsilon$
and the fixed data, the product argument of Section~\ref{sec:v} allows
us to avoid this union with one choice of the $2m-1$ entries. Indeed,
at most $l-1$ sample points fall below the height threshold.

For $z=t_i/t_j$ we have $L_{ij,v}=\log(\max(1,|z|_v)/|1-z|_v)$.
The product formula gives $\sum_v n_v L_{ij,v}=h(z)$.
At finite places $L_{ij,v}\ge0$, with $n_vL_{ij,v}\ge w_v$ if $z$
reduces to one. At infinite places $L_{ij,v}\ge-\log2$. Define
$$
U_v(M)=\sum_{\{i,j\}\in M}L_{ij,v}^+
-\max_{\{i,j\}\in M} L_{ij,v}^+ .
$$
In the truncated count, places of contact with zero or infinity have
total weight at most $c_2(B+L)$ by \eqref{eq:joint}. The subtracted
maximum accounts for contact with one, even if several ratios reduce
to one at the same place. Thus \eqref{eq:V} gives
\begin{equation}\label{eq:excess}
\begin{aligned}
\sum_v n_v U_v(M)
&\le d(F)+c_2(B+L)+\epsilon\sum_{\{i,j\}\in M} h(t_i/t_j)
+O_{m,\epsilon}(1)\\
&\le (c_3+2\epsilon m c_2)(B+L)+O_{m,\epsilon}(1),
\end{aligned}
\end{equation}
with $c_2,c_3$ independent of $m,\epsilon$. The negative parts at
infinity cost at most $m\log2$ in the first line.

Keeping the entire tuple fixed, choose the interpolation subset separately
at each place. Write
$$
T_v=\min_{|I|=l}\max_{\substack{i,j\in I\\ i\ne j}} L_{ij,v}^+,\quad
S_v=\max_{i\le2m}\log|t_i|_v-\min_{i\le2m}\log|t_i|_v.
$$
At a finite place unequal moduli give $L_{ij,v}=0$. An absent extreme
modulus can therefore be inserted into a minimizing set, replacing an
entry unnecessary for the other extreme. At infinity all moduli equal
one. Apply \eqref{eq:span} with these subsets. The same $\alpha,\beta$
occur at all places, so the product formula gives
\begin{equation}\label{eq:allspan}
\sum_v n_v S_v\le l(l-1)\sum_v n_v T_v+O(L).
\end{equation}

Join $i,j$ by an edge when $L_{ij,v}^+\ge T_v$. No $l$ vertices are
independent. By Tur\'an's theorem applied to the complement, the graph
has at least $((2m)^2/(l-1)-2m)/2$ edges. Each appears with probability
$1/(2m-1)$ in a uniform random perfect matching. Removing the largest
summand loses at most one of the selected edges. Consequently
$$
\mathbb E_M U_v(M)\ge
\left(\frac{m(2m-l+1)}{(l-1)(2m-1)}-1\right)T_v
\ge\frac{m}{2l}T_v
$$
for $m\ge8l$. All finite-place sums have finite support for the fixed
tuple. Taking expectations in \eqref{eq:excess} and using
\eqref{eq:allspan} yields
$$
2(B-1)\le 2h(t_2/t_1)\le\sum_v n_v S_v
\le c_4(m^{-1}+\epsilon)(B+L)+c_5 L+O_{m,\epsilon}(1).
$$
The middle inequality uses $\sum_v n_v|\log|a|_v|=2h(a)$ for
$a\in F^\times$. Choose $m$ large and then $\epsilon$ small so that
$c_4(m^{-1}+\epsilon)<1$. This proves $B\ll L$ above the fixed
cardinality threshold.

\subsection{Counting parameters by ideal divisors}
Let $b_v=\max_{P\in S}|\ord_v(t(P))|$ at finite places. By \eqref{eq:joint},
the integral ideal $\mathfrak b=\prod_v\mathfrak p_v^{b_v}$ satisfies
$$
\log\operatorname{Norm}\mathfrak b
=\sum_v b_v\log\#\kappa(v)\ll L
$$
since $[F:\Q]=2$. Every ideal $(t(P))\mathfrak b$ is an integral divisor
of $\mathfrak b^2$. An ideal of norm $n$ in a quadratic field has at most
$\tau(n)^2$ divisors, where $\tau$ is the ordinary divisor function.
Indeed, at most two prime ideals lie over each rational prime and each
exponent is bounded by the corresponding exponent in $n$. At most six
parameters give the same ideal since $F$ is imaginary quadratic.
The estimate $\tau(n)\ll_\delta n^\delta$ for every $\delta>0$ now
gives $\#S\ll_\eta U^\eta$, completing the rational case.

\section{Elliptic curves}\label{sec:ell}
\subsection{Marking the poles}
Suppose $C_0$ has genus one. Choose a pole as origin and identify $C_0$
over a field of bounded degree with the Legendre curve
$$
E_u:\quad y^2=x(x-1)(x-u^2),\quad u\ne0,\pm1 .
$$
Indeed, split the divisor of poles and the cubic in a Weierstrass equation.
Send two roots to $0,1$ by an affine change in $x$, then take one square
root to scale $y$ and another to write the third root as $u^2$.
This gives a common extension of bounded degree for all sample points.
Its discriminant need not be small, so we now descend to a field generated
by marked data.

Write $O$ for the point at infinity on $E_u$ and keep the letters $T,S$
for the images of the poles and sample points. Mark the $D+2$ points of
$S$ with smallest values of
$$
H(P)=1+h(u)+\max_{A\in T}h(x(P-A)),
$$
and let $B$ be the largest marked value. Because $O\in T$, both coordinates
of every marked point have heights $O(B)$ by the equation. For each pole
$A$, the coordinates of $P-A$ have the same bound for a marked $P$.
Thus $A=P-(P-A)$ has projective height $O(B)$. In the addition formula
the slope is a quotient of coordinate differences, or the derivative
of the cubic divided by $2y$ in the doubling case. Opposite summands
give $O$. These formulas bound the height also for differences of two
distinct poles.

Let $F$ be generated by $u$ and the coordinates of the poles and marked
points. It lies in the preceding extension and $d(F)\ll B$. For any
$A\in T$ use $P-A$ as the variable on the same Legendre curve. Translate
the poles and their multiplicities as well, so that $A$ is now at $O$.
In the new variable, temporarily denoted by $P$, take the following
basis of $\mathcal L(H_\infty)$.
\begin{itemize}
\item the function $1$,
\item for each translated pole $W$ and $2\le j\le b_W$,
$x(P-W)^{j/2}$ if $j$ is even and
$y(P-W)x(P-W)^{(j-3)/2}$ if $j$ is odd,
\item for each translated pole $W\ne O$, the function
$(y+y(W))/(x-x(W))$.
\end{itemize}
The functions in the second group have just one pole of the indicated order.
Those in the third group have simple poles at $W$ and $O$. If $W\ne-W$,
the quotient at $-W$ has a removable singularity, with value given by
the derivative of $y$ with respect to $x$. If $W=-W$, the denominator
vanishes to order two and the numerator to order one at $W$. Comparing
first the orders at least two, then the simple poles away from $O$,
proves independence. There are $\deg H_\infty$ functions, so
Riemann--Roch proves spanning.

All marked values are in $F$ and have heights $O(B)$, by the formulas
above, including the derivative at a removable singularity. In the parameter
$q=-x/y$ at $O$, the leading terms of $x,y$ are $q^{-2},-q^{-3}$.
Each simple quotient has leading term $-q^{-1}$. The functional
extracting order $-b_O$ thus has entries in $\{0,1,-1\}$, including
when $b_O=1$. Interpolation in Section~\ref{sec:mark} gives
\eqref{eq:den} and \eqref{eq:lead}. It also shows that the map to the
original curve is defined over $F$ in this model. Every sample point
on the original curve is rational and smooth. Its unique preimage is
fixed by every automorphism over $F$, hence belongs to $E_u(F)$.

\subsection{Controlling contact with the zero section}
Exclude places above two, places where $u$ reduces to $0,\pm1,\infty$,
and those where some nonzero translated pole has nonintegral affine
coordinates. The remaining equation has good reduction and all other
poles stay away from $O$. Also exclude places where any coefficient of
$\bfx$ in the displayed basis is nonintegral or a fixed nonzero component
of its leading vector at $O$ fails to be a unit. By the height bounds on
$u,u\pm1$ and the marked data, \eqref{eq:den} and \eqref{eq:lead}, the
excluded places have total weight $O(B+L)$, even after taking the union
over $A\in T$.

At a remaining place the Laurent expansions about $O$ have integral
coefficients. Indeed $q^2x$ and $-q^3y$ are units with constant term
one in the completed local model, by the Weierstrass equation. Translation
by $-W$ for $W\ne O$ sends the residue disk at $O$ away from $O$ by
the group law of the smooth model. The translates of $x,y$ are therefore
integral and regular on that disk. For the simple quotient the denominator
after multiplication by $q^2$ is a unit. If a sample point reduced to
$O$, the term with unit coefficient of order $-b_O$ would strictly
dominate in one original coordinate and make it nonintegral. This proves
the simultaneous avoidance of $O$ for the sample in every translated
model outside the stated set of places.

\subsection{The log canonical divisor of the fiber power}
Over $\PP^1_u$ take the projective Weierstrass family of $E_u$.
At $s=1/u$ use $x'=s^2x$, $y'=s^3y$, so
$$
y'^2=x'(x'-s^2)(x'-1).
$$
Let $V_m$ be the closure in the $m$-fold fiber product over the base of
its restriction to $u\ne0,\pm1,\infty$.
The generic fiber is geometrically integral. Write $O_i$ for the Cartier
divisor pulled back from the zero section in the $i$-th factor and
$F_\infty$ for the fiber at infinity. Resolve the graph of the rational
map to $(u,x_1,\ldots,x_m)\in(\PP^1)^{m+1}$ and take a projective log
resolution $\pi:W\to V_m$ of the inverse images of the sections and bad
fibers. Over the good base the map to each $x_i\in\PP^1$ extends across
$O_i$ and the sections have normal crossings. We take $\pi$ to be an
isomorphism there. Set $D=(\pi^*\sum_i O_i)_{\red}$.

With a suitable canonical divisor on $W$ we have
\begin{equation}\label{eq:canonical}
K_W+D\ge(m-2)\pi^*F_\infty+\sum_i\pi^*O_i .
\end{equation}
To check this, take the rational top form
$$
\Omega=\mathrm du\wedge\bigwedge_{i=1}^m\frac{\mathrm dx_i}{y_i}.
$$
On the chart at infinity, $\mathrm du=-s^{-2}\mathrm ds$ and
$\mathrm dx_i/y_i=s\,\mathrm dx'_i/y'_i$ modulo $\mathrm ds$.
This accounts for the factor $-s^{m-2}$. After removing that factor,
divide locally by equations of all zero sections through the point.
At smooth fiber points the relative differential is regular and nonzero,
so this division gives at most logarithmic poles along the sections.

At a node of a bad fiber, remove the nonvanishing third factor of the
cubic by taking its square root locally in the \'etale topology.
With $Y^2=(x-a)(x-b)$ and $X=x-(a+b)/2$, where $a,b$ are the
colliding roots, one has
$$
(Y+X)(Y-X)=-(a-b)^2/4,\quad
\dlog(Y+X)=\mathrm dX/Y\pmod{\mathrm dt},
$$
where $t$ is a local base parameter. The second identity follows by
differentiating $Y^2=X^2-(a-b)^2/4$ along the fibers.
Thus the relative differential is a unit times a logarithmic differential
modulo $\mathrm dt$. The divisor of $Y+X$ here is vertical.

At any prime divisor over a bad fiber the divided form pulls back to a
wedge of regular and logarithmic differentials, with one base factor
$\mathrm dt=t\,\dlog t$. Even with simultaneous nodes all polar parts
are multiples of $\mathrm dz/z$ in a common uniformizer $z$ at that divisor.
The wedge has at most a simple pole, canceled by the vanishing factor $t$.
Horizontal poles are simple and supported on $D$. Restoring the local
equations of all sections and the factor at infinity proves
\eqref{eq:canonical}.

The poles of $x_i$ are bounded by $2O_i+2F_\infty$. On the finite
chart $x$ has a double pole along $O$ and is regular elsewhere, and
on the other chart $x=s^{-2}x'$. Thus $1,x_i$ are sections of the
corresponding line bundle. On resolving their base ideal the moving
part defines the map to $\PP^1$ and the fixed part is effective.
It follows outside a proper closed set that
$$
h(x_i)\le2h_{\pi^*O_i}+2h(u)+O_m(1).
$$
Using this in \eqref{eq:canonical}, and also using the lower bound for
each effective $\pi^*O_i$ separately, gives
\begin{align}
h_{K_W+D}&\ge \tfrac12\sum_i h(x_i)-2h(u)-O_m(1),\label{eq:lower1}\\
h_{K_W+D}&\ge (m-2)h(u)-O_m(1).\label{eq:lower2}
\end{align}

\subsection{Uniformity in the parameter}
Take $M$ to be the pullback of $\cO(1,\ldots,1)$ from $(\PP^1)^{m+1}$
under the resolved map. It is big since the map is generically finite.
Its height is $h(u)+\sum_i h(x_i)+O_m(1)$. Outside the excluded places
in the second subsection, reduction is over the good base and avoids
every zero section. The model of $\pi$ is an isomorphism there after
discarding finitely many more primes depending only on $m$.
Consequently the sum of the discriminant and the truncated count is at
most $c(B+L)+O_m(1)$ independently of the translated origin.

Average \eqref{eq:lower1} and \eqref{eq:lower2} and use \eqref{eq:V}
with tolerance $1/8$ and the fixed degree bound for $F$. Outside a
proper closed subset this gives
$$
\tfrac18\sum_i h(x_i)+\left(\frac m2-\frac{17}8\right)h(u)
\le c(B+L)+O_m(1).
$$
For $m\ge8$ the coefficient of $h(u)$ is at least $m/8$. Thus
\begin{equation}\label{eq:finalheight}
\sum_{i=1}^m (h(u)+h(x_i))\le c'(B+L)+O_m(1),
\end{equation}
where $c'$ is independent of $m$.

A proper closed subset of this $(m+1)$-dimensional variety contains
at most finitely many entire good fibers. Each such fiber is irreducible
of dimension $m$ and would be an irreducible component of the exceptional
set. For each of these finitely many parameters apply \eqref{eq:V}
on $E_u^m$ over $\Q(u)$ with $D=\sum_i O_i$ and $M$ the pullback of
$\cO(1,\ldots,1)$ by the $x_i$. The canonical bundle is trivial and
$h(x_i)=2h_{O_i}+O_u(1)$. The same contact estimate and tolerance
$1/8$ give \eqref{eq:finalheight} again, with $mh(u)$ and all fixed
fiber errors absorbed in $O_m(1)$.

For every other good fiber the closed subset restricts to a proper one.
Over the good base the family is embedded in the product of $m$ plane
cubics over the base. Finitely many multihomogeneous equations for the
closure of the exceptional set in this ambient product suffice, and some
equation is nonzero on the fiber in question. The degree bounds of
Section~\ref{sec:v} thus allow a tuple satisfying \eqref{eq:finalheight}
in every sufficiently large subset, uniformly in $u$. The finitely many
fixed fibers have their own bounded selection thresholds. Apply
Lemma~\ref{lem:selection} with $a=D+2$ (here $D$ is the degree bound
of Theorem~\ref{th:curve}), $h_0=h(u)$ and $z_A(P)=x(P-A)$ for $A\in T$.
Each map has fibers of size at most two. This proves Theorem~\ref{th:curve}.

\section{Tube bounds and restriction estimates}\label{sec:width}
\subsection{From curves to tubes}
\begin{proof}[Proof of Theorem~\ref{th:tube}]
Fix $0<\gamma<1/3$. When $1\le U\le R^{1/3-\gamma}$,
Proposition~\ref{prop:cut} with $r=2$ supplies one extra equation of
degree at most $J=J(Q,\gamma)$ in each part for large $R$. Its
homogenization does not vanish identically on the projective quadric.
The irreducible components of the intersection over $\overline\Q$ have
total degree at most $2J$. Ignore any components at infinity and apply
Theorem~\ref{th:curve} to the rest. For bounded $R$ use positive
definiteness to count the whole shell. This proves
$$
\#(\Sphere_Q(R)\cap\Tube_U(\ell))\ll_{Q,\gamma,\eta}U^\eta
\quad(1\le U\le R^{1/3-\gamma}).
$$

Choose $\gamma<\min(1/6,\eta/24)$.
For $R^{1/3-\gamma}<U\le R^{1/3}$ cover the transverse disk by
$O(R^{2\gamma})$ disks of radius $R^{1/3-\gamma}$. Since $U>R^{1/6}$,
the number of tubes is $O(U^{12\gamma})$. Apply the preceding estimate
in each with exponent $\eta/2$ to reach the endpoint.

Now let $w=R^{1/3}\le U\le R$. Make the fixed linear change to the
ordinary sphere as in Section~\ref{sec:diag}. In the new coordinates the
tube radius is $O_Q(U)$ and each sign part has diameter $O_Q(\sqrt{RU})$.
The sphere admits a bounded number of graph charts over tangent disks
with gradients $O(1)$ and second derivatives $O(1/R)$, by scaling a
fixed cover of the unit sphere. In each tangent plane choose a unit
vector $e_2$ perpendicular to the tube axis and complete it to an
orthonormal basis $e_1,e_2$. In projection the two extents along
$e_1,e_2$ are $O_Q(\sqrt{RU})$ and $O_Q(U)$, respectively.

Use rectangles with sides $\sqrt{Rw}$ and $w$ in these directions.
Their number is $O_Q((U/w)^{3/2})$. Expand the graph to first order at
a sample point in each occupied rectangle. The second-order error is
$O((Rw+w^2)/R)=O(w)$ and the linear displacement from the $e_2$
coordinate is also $O(w)$. Hence the points above this rectangle lie
within $O(w)$ of the image of the $e_1$-line under the affine
approximation. Returning to the original coordinates, this region is
covered by $O_Q(1)$ tubes of radius $w$. The endpoint estimate bounds
the total by
$$
O_{Q,\eta}((U/w)^{3/2}w^\eta)
=O_{Q,\eta}(U^{3/2}R^{-1/2}w^\eta),
$$
which proves \eqref{eq:main}.
\end{proof}

\subsection{Restriction to a lifted patch}
\begin{proof}[Proof of Corollary~\ref{cor:restriction}]
Let $v$ be the unit normal and $P$ the orthogonal projection onto
$v^\perp$. In orthonormal coordinates on the plane, majorize the disk
of radius $A$ by a translate of $\chi(\cdot/A)$, where $\chi$ is a
fixed nonnegative smooth compactly supported majorant of the unit disk.
Expanding the square of $u$ against this cutoff gives a Gram matrix
with entries satisfying
$$
|G_{\xi\zeta}|\le C_K A^2(1+A|P(\xi-\zeta)|)^{-K}
$$
for every $K>0$, by Fourier decay. The translation contributes only
a phase. For fixed $A$, partition $v^\perp$ into unit squares. Their
preimages lie in tubes of radius one. Theorem~\ref{th:tube} bounds
the number of frequencies in every square with multiplicity. The
absolute row sums are thus bounded in terms of $A$ for $K>2$,
by summation over the square indices in $\Z^2$. Schur's test and
Parseval give the first estimate.

When $A=U^{-1}$, use squares of side $U$. Each preimage lies in a tube
of radius $U$. By \eqref{eq:main} with exponent $2\eta$ the absolute
row sums are
$$
\ll_\eta U^{-2+2\eta}(1+U^{3/2}R^{-1/2})
\sum_{j\in\Z^2}(1+|j|)^{-K}.
$$
Taking the square root gives \eqref{eq:small}.
\end{proof}

For $d\ge3$, suppose the unit normal belongs to a fixed rational
three-dimensional subspace $V\subset\R^d$. Such a $V$ exists exactly
when the coordinates of the normal span a space over $\Q$ of dimension
at most three. Indeed, expressing the coordinates in a rational basis
of their span writes the vector as a real combination of at most three
rational vectors, and the converse follows by reading off coordinates.
Projection onto $V^\perp$ is rational, so the projected integer lattice
is discrete. A tube of fixed radius about a line parallel to the normal
meets a bounded number of layers of constant projection. On any such
layer the projection onto $V$ lies on a sphere centered at zero.
In a fixed rational basis its coordinates have bounded denominators.
Clearing these and the denominators of the Gram matrix gives an integral
ternary form and an integral right side on each nonempty layer.
Theorem~\ref{th:tube} bounds the count, with the zero-radius layer
handled directly. Using unit cubes and $K>d-1$ proves the fixed-radius
restriction estimate with a constant depending on $A,d,V$.

\begin{remark}\label{rem:area}
Unit area alone does not give a bound uniform in the patch. For $R=5^j$,
$j\ge1$, let $v$ be the unit vector proportional to $(1,\sqrt2R^{-4},0)$.
Take the rectangle $tv+se_3$, $0<t<R^2$, $0<s<R^{-2}$. Even its closure
embeds in $\T^3$. A difference along the first two coordinates cannot be
integral unless it vanishes, by irrationality of the slope, and the third
side length is less than one. Use all $M$ frequencies $(0,m,n)$ with
$m^2+n^2=R^2$ and coefficients $M^{-1/2}$. Each phase on the rectangle
is bounded in absolute value by $2\pi(\sqrt2+1)/R$. For all sufficiently
large $j$, the real part of the sum is at least $\sqrt M/2$. Yet
$M\ge2j+1$ by the distinct Gaussian integers
$(2+i)^a(2-i)^{2j-a}$ for $0\le a\le2j$, using unique factorization.
The restriction norms diverge although the ambient norms are one.
Both shape and normal vary here.
\end{remark}

\subsection{Sharpness of the threshold}
Fix $1/3<\alpha<1$, let $H$ run through large integers and take $U=H^\alpha$.
The box
$$
0\le x\le\sqrt{HU},\quad 0\le y\le U/3,\quad 0\le z-H\le U/3
$$
lies in a tube of radius $U$ about the line $(x,0,H)$. It contains
$\gg H^{1/2}U^{5/2}$ integer points, whereas $x^2+y^2+z^2$ takes only
$O(HU)$ integer values between $H^2$ and $H^2+O(HU)$. Some sphere of
radius $H\le R\le H+O(U)$ thus contributes
$$
M\gg U^{3/2}H^{-1/2}\gg R^{(3\alpha-1)/2}
$$
points. Increasing the tube radius to $R^\alpha$ preserves the lower
bound. This proves the stated sharpness for the Euclidean form.

For these $M$ frequencies take coefficients $M^{-1/2}$ and use the
plane perpendicular to the axis through zero. On a disk of radius
$1/(12U)$, removal of the phase associated to $(0,0,H)$ leaves
arguments of modulus at most $\pi/6$. Thus the restriction norm is
$\gg\sqrt M/U$, showing the necessity of the growth factor in
\eqref{eq:small} along these examples, up to $U^\eta$. For
$U\le R^{1/3}$ a single plane wave gives a lower bound of order $U^{-1}$
on a disk of the same radius.

\medskip
\Needspace{10\baselineskip}
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}